\documentclass[11pt,reqno]{amsart}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{tikz}
\usepackage{url}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={The optimal constant in a theorem of Kahn and Yu on linear extensions is smaller than 1/e}, pdfauthor={Dylan Ireland}}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\numberwithin{equation}{section}

\newcommand{\Pro}{\mathbb P}
\newcommand{\OO}{\mathcal O}
\newcommand{\file}[1]{\texttt{#1}}

\title[The constant in a theorem of Kahn and Yu]{The optimal constant in a theorem of Kahn and Yu on linear extensions is smaller than $1/e$}
\author{Dylan Ireland}
\date{December 2026}

\begin{document}

\begin{abstract}
Let $f$ be a uniformly random linear extension of a finite poset, and let $x,y,z$ be three of its elements. Kahn and Yu
proved in 1998 that $\mathbb P(f(x)<f(y))>1/2$ and $\mathbb P(f(y)<f(z))>1/2$ imply $\mathbb P(f(x)<f(z))>1/4$. Fishburn had
found the upper bound $1/e=0.3678\dots$ for the best constant in 1986, and according to a survey of Chan and Pak, who
ask for its value, Kahn and Yu wrote that $1/e$ is likely to be correct. We show that it is not: the optimal
constant is at most $(4\sin10^\circ)^3<0.3352$. For the proof we take three independent random variables, a constant and
two that come from exponential distributions, and show that they are the limit of the rescaled heights of three elements
in a sequence of posets. We also give an explicit poset with $316$ elements in which the first two probabilities are
larger than $1/2$ and the third one is $0.36766\dots<1/e$. Its linear extensions are counted exactly by a short formula.
The value of the optimal constant remains open.
\end{abstract}

\maketitle

\section{Introduction}

\subsection{The question}

Let $P$ be a finite poset with $n$ elements. A \emph{linear extension} of $P$ is a bijection
$f\colon P\to\{1,\dots,n\}$ such that $v<w$ in $P$ implies $f(v)<f(w)$. We choose $f$ uniformly at random among all linear
extensions of $P$. For $v,w\in P$ we write $v\prec w$ for the event $f(v)<f(w)$, and $\Pro_P(v\prec w)$ for its
probability. So $<$ is the given partial order, and $\prec$ is a random linear order that extends it.

\begin{theorem}[Kahn and Yu \cite{KY}, see {\cite[Theorem 13.7]{CP}}]\label{thm:KY}
Let $x,y,z$ be elements of a finite poset $P$ with $\Pro_P(x\prec y)>\frac12$ and $\Pro_P(y\prec z)>\frac12$. Then
$\Pro_P(x\prec z)>\frac14$.
\end{theorem}

Chan and Pak \cite[Question 13.8]{CP} ask for the optimal constant in place of $\frac14$. We write it as
\begin{equation}\label{eq:kappa}
  \kappa=\inf\bigl\{\Pro_P(x\prec z)\,:\,\Pro_P(x\prec y)>\tfrac12\ \text{and}\ \Pro_P(y\prec z)>\tfrac12\bigr\},
\end{equation}
where $P$ runs through all finite posets and $x,y,z$ through the elements of $P$. The theorem with a number $c$ in place of
$\frac14$ is true for every $c<\kappa$ and false for every $c>\kappa$, and Theorem~\ref{thm:KY} shows that
$\kappa\ge\frac14$.

\subsection{What was known}

Let us write $x\mapsto y$ for $\Pro_P(x\prec y)>\frac12$. Fishburn showed in 1974 that this relation is not transitive: there are posets with
$x\mapsto y$, $y\mapsto z$ and $z\mapsto x$ \cite[Proposition 13.6]{CP}. So the question is how small $\Pro_P(x\prec z)$ can be if
$x\mapsto y$ and $y\mapsto z$. In 1986 Fishburn \cite{Fishburn} studied the function
\[
  f(\lambda,\mu)=\inf\bigl\{\Pro_P(x\prec z)\,:\,\Pro_P(x\prec y)\ge\lambda\ \text{and}\ \Pro_P(y\prec z)\ge\mu\bigr\} .
\]
The result is that $f(\lambda,1-\lambda)\le1/e$ for $0<\lambda<1$ \cite[Theorem 2]{Fishburn}. In particular $f(\frac12,\frac12)\le1/e=0.3678\dots$, and
the paper calls this the best bound that is presently known. The construction does not work for $\lambda+\mu>1$, as is remarked there. For the strict
inequalities in \eqref{eq:kappa} Theorem 3 of the same paper gives $\kappa\le1-\frac14(1+\log4)=0.4034\dots$ The exact value of $f(\lambda,\mu)$ for
$\lambda+\mu\ge1$ and $\max\{\lambda,\mu\}<1$ is offered there as a challenge to interested readers. Since $f(\frac12,\frac12)\le\kappa$, the upper bounds for
$\kappa$ in this paper hold for $f(\frac12,\frac12)$ as well.

Kahn and Yu \cite[Theorem 1.2]{KY} proved Theorem~\ref{thm:KY} even with $\ge\frac12$ in both conditions. They note that by \cite{Fishburn} the constant cannot exceed
$1/e$, \emph{which in fact seems likely to be the correct value}. In the survey of Chan and Pak \cite[Section 13.5]{CP} the bound $1/e$ is stated for the strict
inequalities in Theorem~\ref{thm:KY}. Yu \cite[Theorem 3]{Yu} proved that the relation $\Pro_P(x\prec y)>\varrho$ is transitive for every $\varrho>0.78005$.

Both papers quote Fishburn's upper bounds and give new lower ones. We know of no published upper bound below $1/e$. After the first version of this paper had been made
public on 25 December 2026, the author was told that upper bounds better than the one in Theorem~\ref{thm:main} had been found in September 2026. They are not published, and we have
not seen them.

\subsection{Results}

\begin{theorem}\label{thm:main}
The optimal constant satisfies $\kappa\le(4\sin10^\circ)^3=48\sin10^\circ-8=0.33511\dots<1/e$.
\end{theorem}

The proof is in Sections~\ref{sec:model} and~\ref{sec:limit}. It shows that there are posets for which the three
probabilities are as close as we like to those of a simple model with three independent random variables, but it does not lead to
small examples. The next theorem gives an explicit poset, see Figure~\ref{fig:R}.

\begin{theorem}\label{thm:explicit}
Let $R$ be the union of the three chains
\[
  c_1<c_2<\dots<c_{296},\qquad a_1<a_2<\dots<a_{15}<x,\qquad y<b_1<b_2<b_3
\]
with $316$ elements in total, with the two additional relations $x<c_{178}$ and $c_{144}<y$ and all relations that follow from
these by transitivity. Let $z=c_{167}$. Then
\begin{align*}
  \Pro_R(x\prec y)&=\frac{4155859852242564280697069}{8308854812699555934693575}=0.50017239\dots>\frac12,\\
  \Pro_R(y\prec z)&=\frac{5293076382526}{10582601503175}=0.50016778\dots>\frac12,\\
  \Pro_R(x\prec z)&=\frac{15888484195835828531151723}{43214118407232216744715604}=0.36766882\dots<\frac1e.
\end{align*}
\end{theorem}

\begin{figure}[ht]
\centering
\begin{tikzpicture}
  \draw (0,0) -- (12.6,0);
  \draw (5,0) -- (6.4,1.5) -- (10.6,1.5);
  \draw (0.8,-1.5) -- (2.6,-1.5);
  \draw[dotted] (2.6,-1.5) -- (4.2,-1.5);
  \draw (4.2,-1.5) -- (6.6,-1.5) -- (8.6,0);
  \fill (0,0) circle (2pt);
  \fill (5,0) circle (2pt);
  \fill (7,0) circle (2pt);
  \fill (8.6,0) circle (2pt);
  \fill (12.6,0) circle (2pt);
  \fill (6.4,1.5) circle (2pt);
  \fill (7.8,1.5) circle (2pt);
  \fill (9.2,1.5) circle (2pt);
  \fill (10.6,1.5) circle (2pt);
  \fill (0.8,-1.5) circle (2pt);
  \fill (2.0,-1.5) circle (2pt);
  \fill (5.0,-1.5) circle (2pt);
  \fill (6.6,-1.5) circle (2pt);
  \node[below] at (0,-0.05) {$c_1$};
  \node[below] at (5,-0.05) {$c_{144}$};
  \node[below] at (7,-0.05) {$z=c_{167}$};
  \node[below right] at (8.6,0) {$c_{178}$};
  \node[below] at (12.6,-0.05) {$c_{296}$};
  \node[above] at (6.4,1.55) {$y$};
  \node[above] at (7.8,1.55) {$b_1$};
  \node[above] at (9.2,1.55) {$b_2$};
  \node[above] at (10.6,1.55) {$b_3$};
  \node[below] at (0.8,-1.55) {$a_1$};
  \node[below] at (2.0,-1.55) {$a_2$};
  \node[below] at (5.0,-1.55) {$a_{15}$};
  \node[below] at (6.6,-1.55) {$x$};
  \node[above] at (2.5,0) {\small $142$};
  \node[above] at (6.1,0) {\small $22$};
  \node[above] at (7.8,0) {\small $10$};
  \node[above] at (10.6,0) {\small $117$};
\end{tikzpicture}
\caption{The poset $R$. Smaller elements are on the left. A number on the long chain says how many elements of this chain
lie between the two marked ones.}
\label{fig:R}
\end{figure}

The proof is in Section~\ref{sec:explicit}. The numbers of linear extensions are finite sums of products of binomial
coefficients, and a computer adds them with whole numbers, without rounding.

\section{Three random variables}\label{sec:model}

Let $E$ and $E'$ be independent random variables that have the exponential distribution with mean $1$, so that
$\Pro(E>v)=e^{-v}$ for $v\ge0$. Let $m$ and $d$ be positive numbers. We put
\begin{equation}\label{eq:model}
  X=m-E,\qquad Y=3E'-d,\qquad Z=0 .
\end{equation}

\begin{lemma}\label{lem:model}
Let $\alpha=e^{-m/3}$, $\beta=e^{-d/3}$ and $\varphi(w)=\frac12(3w-w^3)$. Then
\[
  \Pro(X<Y)=\varphi(\alpha\beta),\qquad \Pro(Y<Z)=1-\beta,\qquad \Pro(X<Z)=\alpha^3 .
\]
\end{lemma}

\begin{proof}
We have $\Pro(X<Z)=\Pro(E>m)=e^{-m}=\alpha^3$ and $\Pro(Y<Z)=\Pro(E'<d/3)=1-e^{-d/3}=1-\beta$. Let $t=m+d$. Then $X<Y$ means
$E+3E'>t$. If $E'=v$ is given, this has probability $1$ for $v>t/3$ and probability $e^{-(t-3v)}$ for $v\le t/3$. So
\[
  \Pro(X<Y)=e^{-t/3}+\int_0^{t/3}e^{-v}e^{-(t-3v)}\,dv
  =e^{-t/3}+e^{-t}\cdot\frac{e^{2t/3}-1}2=\frac{3e^{-t/3}-e^{-t}}2 .
\]
This is $\varphi(\alpha\beta)$, because $e^{-t/3}=\alpha\beta$.
\end{proof}

\begin{lemma}\label{lem:sine}
The function $\varphi$ is strictly increasing on $[0,1]$, and $\varphi(2\sin10^\circ)=\frac12$.
\end{lemma}

\begin{proof}
We have $\varphi'(w)=\frac32(1-w^2)>0$ for $0\le w<1$. For $w=2\sin\theta$ we get
$\varphi(w)=3\sin\theta-4\sin^3\theta=\sin3\theta$, and $\sin30^\circ=\frac12$.
\end{proof}

Let $\alpha_0=4\sin10^\circ=0.694592\dots$ If $\alpha_0<\alpha<1$, then we can choose $\beta<\frac12$ so close to $\frac12$ that
$\alpha\beta>\frac12\alpha_0=2\sin10^\circ$. For these numbers the lemmas give
\begin{equation}\label{eq:good}
  \Pro(X<Y)>\tfrac12,\qquad \Pro(Y<Z)>\tfrac12,\qquad \Pro(X<Z)=\alpha^3 .
\end{equation}
For example, $\alpha=\frac7{10}$ and $\beta=\frac{499}{1000}$ give the probabilities $0.50264\dots$, $0.501$ and $0.343$, and the last
one is already smaller than $1/e$. If $\alpha$ tends to $\alpha_0$, then $\Pro(X<Z)$ tends to $\alpha_0^3$. The equation
$\varphi(\frac12\alpha_0)=\frac12$ says that $\alpha_0^3=12\alpha_0-8$, so that
\begin{equation}\label{eq:value}
  \alpha_0^3=48\sin10^\circ-8=0.33511\dots
\end{equation}

\section{The three variables as a limit of posets}\label{sec:limit}

\subsection{Heights}

The \emph{order polytope} $\OO(P)$ of a finite poset $P$ is the set of all maps $h\colon P\to[0,1]$ with $h(v)\le h(w)$ whenever
$v<w$ in $P$ \cite{Stanley}. Let $h$ be a uniformly random point of $\OO(P)$. We call $h(v)$ the height of $v$. With probability
$1$ the $n$ heights are different, and then their order defines a linear extension $f$ of $P$. For each linear extension the set of
all $h$ with this order has the volume $1/n!$. Hence $f$ is uniformly distributed, and
\begin{equation}\label{eq:heights}
  \Pro_P(v\prec w)=\Pro\bigl(h(v)<h(w)\bigr)\qquad\text{for all }v\ne w\text{ in }P .
\end{equation}
If $P$ is the disjoint union of several posets, without relations between them, then $\OO(P)$ is the product of their order
polytopes. In this case the heights in different parts are independent, and those in one part are distributed as if this
part were the whole poset. If we turn $P$ upside down, then the map $h\mapsto1-h$ carries one order polytope to the other and keeps
volumes, so the heights of the new poset are distributed as $1-h$.

We use the beta distribution with parameters $p,q>0$, whose density on $(0,1)$ is proportional to $t^{p-1}(1-t)^{q-1}$. Its mean is
$p/(p+q)$, and its variance is
\begin{equation}\label{eq:beta}
  \frac{pq}{(p+q)^2(p+q+1)}\le\frac1{4(p+q+1)} .
\end{equation}

\subsection{An element whose height is almost fixed}

For $N\ge1$ let $U_N$ be the poset that consists of an element $z$, of $N$ elements below $z$ and of $N$ elements above $z$, with
only the relations that follow from this. If $h(z)=t$ is given, then the other heights form an arbitrary point of
$[0,t]^N\times[t,1]^N$. So the density of $h(z)$ is proportional to $t^N(1-t)^N$, and $h(z)$ has mean $\frac12$ and variance at most
$1/(8N)$.

\subsection{An element at an exponential distance}

For integers $k,r,s\ge0$ let $T(k,r,s)$ be the poset that consists of two elements $x<t$, of $k$ elements below $x$, of $s$ more
elements below $t$ and of $r$ elements above $t$, again with only the relations that follow from this. If the heights $h(x)=v$ and
$h(t)=\tau$ with $v<\tau$ are given, then the other heights form an arbitrary point of $[0,v]^k\times[0,\tau]^s\times[\tau,1]^r$. So
the pair $(h(x),h(t))$ has a density proportional to $v^k\tau^s(1-\tau)^r$ on $0<v<\tau<1$. In the variables $\rho=v/\tau$ and
$\tau$ the density is proportional to
\[
  \rho^k\cdot\tau^{k+s+1}(1-\tau)^r\qquad(0<\rho<1,\ 0<\tau<1),
\]
because $dv=\tau\,d\rho$. This is a product. So $h(t)$ has the beta distribution with parameters $k+s+2$ and $r+1$, the ratio
$h(x)/h(t)$ is independent of $h(t)$, and $\Pro(h(x)/h(t)\le\rho)=\rho^{k+1}$ for $0\le\rho\le1$. Hence $E=-(k+1)\log(h(x)/h(t))$
satisfies $\Pro(E\ge v)=e^{-v}$ for $v\ge0$. In other words,
\begin{equation}\label{eq:product}
  h(x)=h(t)\,e^{-E/(k+1)},
\end{equation}
where $E$ is exponential with mean $1$ and independent of $h(t)$.

\begin{lemma}\label{lem:limit}
Let $c$ be a positive integer and $m>0$, and let $K$ run through the multiples of $c$. Put
\[
  k=\frac Kc,\qquad A=\Bigl\lfloor\frac{K^3}2+\frac{mK^2}2\Bigr\rfloor,\qquad s=A-k-2,\qquad r=K^3-A-1 .
\]
For all large $K$ the numbers $r$ and $s$ are not negative, and for $K\to\infty$ the random variable
$2K\bigl(h(x)-\frac12\bigr)$ in the poset $T(k,r,s)$ converges in distribution to $m-cE$, where $E$ is exponential with mean $1$.
\end{lemma}

\begin{proof}
The first statement is clear, because $A/K^3$ tends to $\frac12$. By the choice of $s$ and $r$ the height $h(t)$ has the beta
distribution with parameters $A$ and $K^3-A$. Its mean $A/K^3$ differs from $\frac12+\frac m{2K}$ by at most $K^{-3}$, and its
variance is at most $1/(4K^3)$ by \eqref{eq:beta}. So the random variable $H_K=2K\bigl(h(t)-\frac12\bigr)$ has a mean that
differs from $m$ by at most $2K^{-2}$, and a variance of at most $1/K$. By Chebyshev's inequality $H_K$ tends to $m$ in
probability, and therefore $h(t)$ tends to $\frac12$ in probability. Only the distribution for each single $K$ matters, so we may
assume that the variable $E$ in \eqref{eq:product} is the same for all $K$. By \eqref{eq:product} we have
\[
  2K\bigl(h(x)-\tfrac12\bigr)=H_K-2h(t)\cdot K\bigl(1-e^{-E/(k+1)}\bigr).
\]
Since $K/(k+1)$ tends to $c$ and $(1-e^{-v})/v$ tends to $1$ for $v\to0$, the last factor $K(1-e^{-E/(k+1)})$ tends to $cE$ for every
value of $E$. So the right side tends to $m-cE$ in probability, and this implies convergence in distribution.
\end{proof}

\subsection{The posets}

Let $0<\alpha<1$ and $0<\beta<1$, and let $m=-3\log\alpha$ and $d=-3\log\beta$ as in Section~\ref{sec:model}. For a large multiple $K$
of $3$ let $P_K$ be the disjoint union of the following three posets, with no relations between them.
\begin{itemize}
\item The poset $T(k,r,s)$ of Lemma~\ref{lem:limit} for $c=1$ and the number $m$, with its element $x$.
\item The poset $T(k,r,s)$ of Lemma~\ref{lem:limit} for $c=3$ and the number $d$ in place of $m$, turned upside down. We call $y$ the
element that was called $x$ in the lemma.
\item The poset $U_N$ for $N=K^3$, with its element $z$.
\end{itemize}

\begin{proposition}\label{prop:limit}
If $K\to\infty$ through the multiples of $3$, then
\[
  \Pro_{P_K}(x\prec y)\to\varphi(\alpha\beta),\qquad \Pro_{P_K}(y\prec z)\to1-\beta,\qquad
  \Pro_{P_K}(x\prec z)\to\alpha^3 .
\]
\end{proposition}

\begin{proof}
Let $X_K=2K(h(x)-\frac12)$, $Y_K=2K(h(y)-\frac12)$ and $Z_K=2K(h(z)-\frac12)$. We compare them with the variables
\eqref{eq:model}. By Lemma~\ref{lem:limit}, $X_K$ converges in distribution to $m-E=X$. Turning a poset upside down replaces $h$ by
$1-h$ and so changes the sign of $2K(h-\frac12)$. So Lemma~\ref{lem:limit} says that $-Y_K$ converges in distribution to a variable
distributed as $d-3E'$, which means that $Y_K$ converges in distribution to $3E'-d=Y$. The variable $Z_K$ has mean $0$ and a
variance of at most $4K^2/(8K^3)=1/(2K)$, so it converges to $0=Z$.

The three elements lie in different parts of $P_K$. Hence $X_K,Y_K,Z_K$ are independent for every $K$, and $X,Y,Z$ are
independent as well. So the triple $(X_K,Y_K,Z_K)$ converges in distribution to $(X,Y,Z)$, and the differences $Y_K-X_K$,
$Z_K-Y_K$ and $Z_K-X_K$ converge in distribution to
\[
  Y-X=E+3E'-(m+d),\qquad Z-Y=d-3E',\qquad Z-X=E-m .
\]
Each of these three random variables has a density. So there are no ties in the limit: each of them is $0$ with probability $0$, and
its distribution function is continuous at $0$. Therefore $\Pro(Y_K-X_K>0)$ tends to $\Pro(Y-X>0)$, and the same is true for the other two
differences. By \eqref{eq:heights} we have $\Pro_{P_K}(x\prec y)=\Pro(Y_K-X_K>0)$, and so on, and Lemma~\ref{lem:model} gives the
limits.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Let $\alpha_0<\alpha<1$, and choose $\beta<\frac12$ as before \eqref{eq:good}. By Proposition~\ref{prop:limit} and \eqref{eq:good} we
have $\Pro_{P_K}(x\prec y)>\frac12$ and $\Pro_{P_K}(y\prec z)>\frac12$ for all large $K$. So $\kappa\le\Pro_{P_K}(x\prec z)$ for these $K$, and
for $K\to\infty$ we get $\kappa\le\alpha^3$. This holds for every $\alpha>\alpha_0$, so $\kappa\le\alpha_0^3$. The value is
\eqref{eq:value}.
\end{proof}

\subsection{Remark}

The mechanism behind Lemma~\ref{lem:limit}, an element whose height has an exponential distribution next to one whose height is almost fixed, is not new. Aires and Kahn
\cite[Section 11]{AK} used it in 2025, with a complete proof in \cite[Example 5.2]{Aires}, to show that two elements $x$ and $y$ with the same average height in a random linear extension can have $\Pro_P(x\prec y)\le1/e+\varepsilon$
for every $\varepsilon>0$. This is the case of one exponential variable, $X=1-E$ and $Z=0$. By a theorem of Gr\"unbaum $\Pro_P(x\prec y)\ge1/e$ for all such pairs, see Brightwell
\cite[Section 4.2]{Brightwell}, so this also answers the question that Brightwell asks there. We use two such variables of different size.

\section{The poset with 316 elements}\label{sec:explicit}

\subsection{Where it comes from}

The poset $P_K$ has $4K^3-1$ elements. Most of them are needed to keep three heights almost fixed, independently of each other: the
height of $z$, the height of the element $t$ above $x$, and the height of the corresponding element below $y$. But only the differences of these
heights matter. In the poset $R$ of Theorem~\ref{thm:explicit} the three elements lie on one long chain, as $c_{167}$, $c_{178}$ and
$c_{144}$, and then the differences fluctuate mainly because of the elements of the chain that lie between them. The $15$ elements below $x$ and
the $3$ elements above $y$ have the same task as the $k$ elements in Lemma~\ref{lem:limit}. The numbers in $R$ were found by a computer
search among posets of this form. The search found no smaller example of this form, but it was not complete. This explanation is not used in the
proof.

\subsection{Counting}

Let $f$ be a linear extension of $R$. Let $i$ be the number of elements $c_1,c_2,\dots$ of the long chain that come before $x$, and let $j$ be the
number of those that come before $y$. The relations $x<c_{178}$ and $c_{144}<y$ say that
\begin{equation}\label{eq:D}
  0\le i\le177,\qquad 144\le j\le296 .
\end{equation}
Since $z=c_{167}$, we have $x\prec z$ exactly for $i\le166$, and $y\prec z$ exactly for $j\le166$.

\emph{Linear extensions with $x\prec y$.} Here $i\le j$. The elements before $x$ are $c_1,\dots,c_i$ and $a_1,\dots,a_{15}$. Between $x$ and
$y$ there are only $c_{i+1},\dots,c_j$. After $y$ there are $c_{j+1},\dots,c_{296}$ and $b_1,b_2,b_3$. Two chains with $p$ and $q$ elements
can be merged in $\binom{p+q}p$ ways, and the relations between the three blocks hold automatically. So the number of these linear extensions with
given $i\le j$ is
\begin{equation}\label{eq:A}
  A(i,j)=\binom{i+15}{15}\binom{299-j}3 .
\end{equation}

\emph{Linear extensions with $y\prec x$.} Here $j\le i$. Let $g$ be the number of the elements $a_1,\dots,a_{15}$ that come before $y$, and let
$\ell$ be the number of the elements $b_1,b_2,b_3$ that come before $x$. Before $y$ there are $c_1,\dots,c_j$ and $a_1,\dots,a_g$. Between $y$
and $x$ there are $c_{j+1},\dots,c_i$, then $a_{g+1},\dots,a_{15}$, and $b_1,\dots,b_\ell$. After $x$ there are $c_{i+1},\dots,c_{296}$ and
$b_{\ell+1},\dots,b_3$. So the number of these linear extensions with given $j\le i$ is
\begin{equation}\label{eq:B}
  B(i,j)=\sum_{g=0}^{15}\sum_{\ell=0}^{3}\binom{j+g}g\,\frac{(i-j+15-g+\ell)!}{(i-j)!\,(15-g)!\,\ell!}\,\binom{299-i-\ell}{3-\ell} .
\end{equation}

\begin{proof}[Proof of Theorem~\ref{thm:explicit}]
The number of linear extensions of $R$ is
\[
  \sum_{i\le j}A(i,j)+\sum_{j\le i}B(i,j)=2401624630481930445587569692300,
\]
where $i$ and $j$ satisfy \eqref{eq:D}. The first sum is the number of those with $x\prec y$. If we keep only the terms with $j\le166$ in both
sums, we get the number of those with $y\prec z$, and if we keep only the terms with $i\le166$, we get the number of those with $x\prec z$. The
quotients are the three fractions in the theorem. We have evaluated the sums by computer, in whole numbers, see Section~\ref{sec:programs}. The first two are larger than $\frac12$, as one sees by doubling the numerators, and the
third one is smaller than $0.36787$, while $1/e=0.367879\dots$
\end{proof}

A second way to count uses no formula for this special poset. An \emph{order ideal} is a set $I\subseteq R$ that contains with every element
all smaller ones. Let $\mathrm{down}(I)$ be the number of linear extensions of $I$, and let $\mathrm{up}(I)$ be the number of linear
extensions of $R\setminus I$. Both follow by recursion, if one adds the elements one at a time. The number of linear extensions with
$v\prec w$ is the sum of $\mathrm{down}(I)\cdot\mathrm{up}(I\cup\{v\})$ over all order ideals $I$ that contain neither $v$ nor $w$ and for which
$I\cup\{v\}$ is an order ideal. The poset $R$ has only $5933$ order ideals, and the sums give the same four numbers.

\section{Programs}\label{sec:programs}

Two programs accompany this paper as ancillary files, together with the list of the $315$ covering relations of $R$ in the file \file{poset.json}.
They are written in Python and need no other packages.

The program \file{verify.py} evaluates the sums in the proof of Theorem~\ref{thm:explicit} in whole numbers. It compares the formulas \eqref{eq:A} and
\eqref{eq:B}, for all $84$ posets of the same form with at most $8$ elements, with a count over all permutations.

The program \file{second\_check.py} shares no code with the first one. It reads the relations of $R$ and counts with order ideals, as described at the
end of Section~\ref{sec:explicit}. It also evaluates the three probabilities for the posets $P_K$ of Section~\ref{sec:limit} by numerical
integration and compares them with the limits in Proposition~\ref{prop:limit}. This last part is an illustration in floating-point numbers.

No computation is used in the proof of Theorem~\ref{thm:main}.

\section{Open questions}

The value of $\kappa$ remains open. We know that $\frac14\le\kappa\le0.33512$. According to \cite[Section 3]{DDD}, the theorem of Kahn and Yu holds for
random points of arbitrary convex bodies in place of order polytopes, and in this larger class the constant $\frac14$ is optimal. So a better lower
bound has to use more about order polytopes than their convexity.

We do not believe that $(4\sin10^\circ)^3$ is the optimal constant. The following is numerical evidence only, and we have no proof of it. If the
factor $3$ in \eqref{eq:model} is replaced by another one, then the best value in floating-point calculations is about $0.3342$, for a factor near
$3.6$. A model in which $X$ and $Y$ are not independent, but have a joint density of exponential form on a triangle, gives about $0.315$. We have not
proved that this second model is a limit of posets.

We also do not know the smallest number of elements of a poset with $\Pro_P(x\prec y)>\frac12$, $\Pro_P(y\prec z)>\frac12$ and
$\Pro_P(x\prec z)<1/e$.

\subsection*{Acknowledgments}
The proofs, the programs and the text were made with generative AI tools under the author's direction. The author takes full responsibility for the
contents.

\end{document}